\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=167mm,top=22mm,bottom=22mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}

\usepackage{enumitem,xcolor,fancyhdr,etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{.55em}{}{\PackageError{paper}{Check section spacing}{}}
\makeatother
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={Exceptional parameters of random matrix products},pdfsubject={Logarithmic capacity and prescribed lower growth}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\numberwithin{equation}{section}
\hypersetup{bookmarksdepth=2}
\newcommand{\cH}{\mathcal H}

\newcommand{\R}{\mathbb R}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,d}
\newcommand{\wt}{\widetilde}
\newcommand{\bP}{\mathbb P}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\EE}{\mathbb E}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\bbS}{\mathbb S}
\newcommand{\SL}{\mathrm{SL}(2,\R)}

\newcommand{\Rot}{\operatorname{rot}}
\newcommand{\cp}{\operatorname{Cap}}
\newcommand{\clog}{\operatorname{cap}_{\log}}

\newcommand{\dimH}{\dim_{\rm H}}
\newcommand{\Leb}{\mathcal L}

\newcommand{\one}{\mathbf{1}}

\AtBeginDocument{\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}}
\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Exceptional parameters of random matrix products\par}
\medskip
{\large Logarithmic capacity and prescribed lower growth\par}
\medskip
{\normalsize Sponsored by \textbf{Axel Hu}\par}
{\small Research, writing and Lean formalization by OpenAI Codex\par}
\end{center}

\begin{abstract}
For a monotone family of independent random products in
$\SL$ we determine the logarithmic capacity of the parameters
where growth is exceptionally slow. Even the set where the lower
exponent vanishes has full capacity on every subinterval of
nonuniform hyperbolicity. It has Hausdorff dimension zero.
One can prescribe the exact lower exponent as a fraction of the
Lyapunov exponent, simultaneously for countably many independent
samples. At any common parameter, two samples cannot have
macroscopic deficits at comparable times infinitely often.
In fact, every nontrivial limiting time profile consists of
three linear pieces. The set of minimum growth ratios of
these profiles can be prescribed exactly.

We give a series test for a class of energies and Hausdorff
measures, with compact approximation of arbitrary finite-energy
probabilities in the divergent case. For unrestricted gauges
there is a distinction according to the absolutely continuous
part of the rotation measure. In the one-dimensional Anderson
model the capacity theorem holds for every bounded nonconstant
single-site law. We also give finite-valued examples where the
distinction for gauges is necessary.
\end{abstract}

\begingroup
\small
\tableofcontents
\endgroup

\section{Exceptional growth}\label{s:intro}

\subsection{Setting}
Let $J$ be a compact interval with nonempty interior. Choose
independent copies $A_i$ of a random $C^1$ map from $J$ to
$\SL$. Put
\[
 T_{[j,k]}(a)=A_k(a)\cdots A_{j+1}(a),\qquad
 T_k=T_{[0,k]},\qquad T_{[j,j]}=I .
\]
We use the Euclidean operator norm. The hypotheses are those of
the monotone parametric theorem of Gorodetski and Kleptsyn
\cite{GK}, on an interval of nonuniform hyperbolicity.
More precisely, we assume the following.
\begin{enumerate}
\item The maps and their first derivatives are uniformly bounded.
For some $\delta>0$, for every letter $A$, parameter $a$ and
nonzero real vector $v$,
\begin{equation}\label{e:speed}
     \det(A(a)v,A'(a)v)\ge\delta\|A(a)v\|^2 .
\end{equation}
One may reverse the parameter for the opposite sign.
\item For each $a$, the support $\mathcal A_a$ of the matrix
law generates a noncompact closed group preserving no nonempty
finite set of lines.
\item At every $a$ there is no uniform exponential growth over
all words from $\mathcal A_a$. In other words there are no
$C>0,\sigma>1$ for which every product of length $n$ has
norm at least $C\sigma^n$ for all $n\ge1$.
\end{enumerate}
We can use the support of the law on $C^1$ paths for the letters.
Each $\mathcal A_a$ is the closure of their evaluations at $a$.
All choices in the proofs involving a neighbourhood of a word
use actual support. Write $\lambda(a)$ for the Lyapunov
exponent. It is continuous and strictly positive. Set
\begin{equation}\label{e:growth}
  u_k(a)=\frac{\log\|T_k(a)\|}{k\lambda(a)},\qquad
  \ell(a)=\liminf_{k\to\infty} u_k(a),\quad
  S_0=\{\ell=0\},\quad S_e=\{\ell<1\}.
\end{equation}
At every fixed parameter $u_k\to1$ almost surely. With the
sample fixed instead, \cite[Theorem 1.6]{GK} gives, almost
surely, $\limsup u_k=1$ at every parameter, a dense $G_\delta$
set $S_0$, and $\dimH S_e=0$.

\subsection{Capacity and independent samples}

For bounded Borel sets let $\clog E$ be $\exp(-\inf_\mu
\iint\log(1/|x-y|)\dd\mu(x)\dd\mu(y))$, over probabilities
with compact support in $E$, with value zero if none have finite
energy. For a subinterval $I$ of positive length this equals
$|I|/4$.

\begin{theorem}\label{t:log}
Almost surely, for every nondegenerate subinterval $I$ of $J$,
\begin{equation}\label{e:log}
         \clog(S_0\cap I)=\clog(S_e\cap I)=|I|/4 .
\end{equation}
\end{theorem}

The capacity question is raised in
\cite[Section 1.1]{KQ} and \cite[Section 1.3]{Q}. See also
\cite[p.~5, footnote]{GS} and \cite[Remark 1.3]{Sod}.
Theorem~\ref{t:log} gives full capacity for the products
themselves. We do not need to verify the spacing and averaging
criteria proposed in \cite{Q}.

Take independent sequences with this same law, indexed by
$s=1,2,\ldots$, and use superscripts $s$ for their quantities
in \eqref{e:growth}. For $\theta\in[0,1]^{\N}$ put
\[
  E_\theta=\{a\in J: \ell^{(s)}(a)=\theta_s
                          \text{ for every }s\}.
\]
Write $\mathbf 1$ for the constant vector one and $e_s$ for
a coordinate vector.

\begin{theorem}\label{t:joint}
Almost surely the following hold.
\begin{enumerate}
\item At every $a\in J$ the accumulation set of
$(u_k^{(s)}(a))_s$ in the product topology is
\begin{equation}\label{e:axes}
  \bigcup_{s\ge1}
      \{\mathbf1-t e_s:0\le t\le 1-\ell^{(s)}(a)\}.
\end{equation}
Indeed, for two different samples and fixed $b<1$, there
are no arbitrarily large comparable times at which both
normalized values are at most $b$ at a common parameter.
The common parameter is allowed to vary with the times.
\item Simultaneously for all $\theta$, $\clog(E_\theta\cap I)=
|I|/4$ for every nondegenerate interval $I\subset J$.
\end{enumerate}
\end{theorem}

Here comparable means that the ratio is restricted to a given
compact subinterval of $(0,\infty)$. The same conclusions hold
for any finite number of samples, including one. For instance,
with two samples almost surely the parameters with \emph{both}
lower exponents zero have full capacity, yet there are no such
parameters at which the two normalized values tend to zero
along the same subsequence.

\subsection{Entire time profiles}

We can prescribe considerably more than one lower limit. At a
given parameter let $X_N^{(s)}$ be the polygonal interpolation
through
\[
     X_N^{(s)}(k/N)=\frac{\log\|T_k^{(s)}\|}{N\lambda},
                           \qquad k\ge0 .
\]
Take limits as $N\to\infty$, uniformly on compact subintervals
of $[0,\infty)$ in each coordinate. Define
\begin{equation}\label{e:model}
      C_{q,y}(t)=\min\{t,\max((1+q)y-t,t-(1-q)y)\},
                \quad 0\le q<1,\quad y>0 .
\end{equation}
The ratio $C_{q,y}(t)/t$ has its unique minimum $q$ at $y$.
For sample $s$ let $F_s(a)$ consist of $1$ and all $q<1$
for which $C_{q,1}$ is a subsequential limit of $X_N^{(s)}$
at $a$. For a list $\mathcal F=(F_s)_s$ of closed subsets
of $[0,1]$ containing $1$ define
\[
             E(\mathcal F)=\{a\in J:F_s(a)=F_s
                                      \text{ for every }s\}.
\]

\begin{theorem}\label{t:profiles}
Almost surely the following hold.
\begin{enumerate}
\item At every parameter the joint limits consist of the
identity functions $t\mapsto t$, with at most one coordinate
$s$ replaced by any $C_{q,y}$ with
$q\in F_s(a)\setminus\{1\}$ and $y>0$. Each $F_s(a)$ is
closed, with minimum $\ell^{(s)}(a)$.
\item At every parameter, for any one sample and $0\le b<1$,
the accumulation set of $N^{-1}\#\{1\le k\le N:u_k\le b\}$
is $[0,D_b]$, where
\begin{equation}\label{e:proportion}
   D_b=\begin{cases}
     1-\dfrac{(1+\ell)(1-b)}{(1-\ell)(1+b)},&\ell<b,\\
     0,&\ell\ge b .
   \end{cases}
\end{equation}
\item Simultaneously for every list $\mathcal F$, the set
$E(\mathcal F)$ has full logarithmic capacity in every
subinterval of $J$.
\end{enumerate}
\end{theorem}

Thus even the demand that a chosen list be \emph{exact},
excluding all other depths, leaves the capacity unchanged.
One can prescribe a Cantor set of minima in one sample and
just a single nontrivial minimum in another.

\subsection{A series test}

Write $t(r)=\max(0,\log(1/r))$ for $r>0$. A profile is a
continuous nondecreasing function $P:[0,\infty)\to[1,\infty)$
tending to infinity. Define
\begin{align}
 I_P(\mu)&=\iint P(t(|x-y|))\dd\mu(x)\dd\mu(y),\notag\\
 \cp_P(E)&=\sup_{\mu}1/I_P(\mu),\qquad
 h_P(r)=1/P(t(r)) .\label{e:cap}
\end{align}
Use the value infinity for the kernel on the diagonal and
$h_P(0)=0$. The supremum is over probabilities with compact
support in $E$, with zero for an empty supremum. By approximation
on $E$ we mean that each indicated probability is a weak limit
of such compactly supported probabilities with energies tending
to its own. For Hausdorff measure we use countable covers and
evaluate gauges on diameters.

\begin{theorem}\label{t:energy}
On the same event as in Theorem~\ref{t:joint}, take any profile
with $\log P(t)=o(t)$.
\begin{enumerate}
\item If $\sum_{n\ge1}1/P(n)<\infty$, then $\cH^{h_P}$ and
$\cp_P$ vanish on every $S_e^{(s)}$.
\item If $\sum_{n\ge1}1/P(n)=\infty$, then for every $\mathcal F$
and every relatively open $U\subset J$ one has
\begin{equation}\label{e:energy}
              \cp_P(E(\mathcal F)\cap U)=\cp_P(U).
\end{equation}
There is approximation on $E(\mathcal F)\cap U$ of every finite-energy
probability carried by $U$. If $U$ is nonempty, a compact subset
of $E(\mathcal F)\cap U$ has infinite $\cH^{h_P}$-measure.
\end{enumerate}
\end{theorem}

For example the divergent range for
$P(t)=(1+t)(\log(e+t))^b$, $b\ge0$, is $b\le1$.
The theorem does not require doubling. To approximate
the logarithmic energy even on intervals of diameter greater
than one, take $P(t)=1+t$. Then the difference between the two
kernels off the diagonal extends to a bounded continuous function
on $J^2$. Finite-energy probabilities do not charge endpoints.
Thus Theorem~\ref{t:energy} implies
Theorem~\ref{t:profiles}(iii). Taking
$F_s=\{1,\theta_s\}$ then gives Theorem~\ref{t:joint}(ii)
and hence Theorem~\ref{t:log}.

\subsection{Arbitrary gauges and the rotation measure}

Denote by $\rho$ the Stieltjes measure of the mean translation
number on the projective circle, normalized to circumference one.
It is a finite atomless measure of full support. We review its
definition in Section~\ref{s:rot}. The next two statements
use $S_e$ for any one sample and $E(\mathcal F)$ for the whole
collection. They distinguish the cases where the
restriction of $\rho$ to an open interval $I\subset J$ has a
nonzero absolutely continuous part and where it is singular.
Here and below absolute continuity or singularity without further
qualification is relative to length.

\begin{theorem}\label{t:gauge}
Let $h$ be continuous and nondecreasing, with $h(0)=0$,
$h(r)>0$ for $r>0$, and $h(r)/r$ nonincreasing near zero.
\begin{enumerate}
\item If $\sum_{n\ge1} h(e^{-n})<\infty$, then almost surely
$\cH^h(S_e)=0$.
\item If the sum diverges and $\rho|_I$ has a nonzero absolutely
continuous part, then almost surely, for every $\mathcal F$, a
compact subset of $E(\mathcal F)\cap I$ has infinite $\cH^h$-measure.
\item If $\rho|_I$ is singular, there is a deterministic $h$
of this kind with divergent sum for which almost surely
$\cH^h(S_e\cap I)=0$.
\end{enumerate}
\end{theorem}

For an arbitrary profile subject only to local integrability of
the kernel in one dimension, put
\begin{equation}\label{e:B}
        B(t)=e^t\int_t^\infty e^{-u}P(u)\dd u<\infty .
\end{equation}
It is the mean of the kernel on $[0,e^{-t}]$ with pole at zero.
For example, $B$ is comparable to $P$ if $P(2t)\lesssim P(t)$
for large $t$.

\begin{theorem}\label{t:arbitrary}
\leavevmode
\begin{enumerate}
\item If $\sum_{n\ge1}1/B(n)<\infty$, then almost surely
$\cp_P(S_e)=0$.
\item If the sum diverges and $\rho|_I$ has a nonzero absolutely
continuous part, then almost surely, for every $\mathcal F$,
$\cp_P(E(\mathcal F)\cap I)>0$.
If length on $I$ is absolutely continuous with respect to $\rho$,
there is approximation on $E(\mathcal F)\cap I$ of every finite-energy
probability carried by $I$, and $\cp_P(E(\mathcal F)\cap I)=\cp_P(I)$.
\item If $\rho|_I$ is singular, there is a deterministic profile
satisfying \eqref{e:B} with divergent sum for which almost surely
$\cp_P(S_e\cap I)=0$.
\end{enumerate}
\end{theorem}

In Theorems~\ref{t:gauge} and \ref{t:arbitrary} the law,
interval and test function in each assertion are fixed before
drawing the sample. For fixed $h$ or $P$ the positive conclusions
hold simultaneously on all eligible open intervals, by using a
countable basis and compact exhaustion.

\subsection{The Anderson model and previous work}

For the one-dimensional transfer matrices
\begin{equation}\label{e:and}
                 \begin{pmatrix} E-V_i&-1\\1&0\end{pmatrix}
\end{equation}
take any bounded i.i.d.\ real potentials with nonconstant law.
Theorems~\ref{t:log}--\ref{t:arbitrary} apply on every interval
in the almost sure spectrum. Here $\rho$ is proportional to the
density of states measure. Theorem~\ref{t:gauge}(ii) thus gives,
in particular, the zero lower exponent case asked about in
\cite[Remark 1.1]{Sod}, for each prescribed gauge.
Here $\Lambda_0=S_0$ in the notation of \cite{Sod}.
For each fixed gauge, divergence of $\int_0^1 h(r)\,\dd r/r$
is equivalent to divergence of $\sum_{n\ge1}h(e^{-n})$.
The comparison $h(2r)\le 2h(r)$ near zero also allows the
radius convention of \cite{Sod}. Under the assumptions there the
single-site law has bounded density. The weaker requirement of
an absolutely continuous component in our theorem is imposed on
the rotation measure. In Section~\ref{s:examples} we also give
finite-valued Anderson models where (iii) of both theorems
applies on every open interval in the spectrum.

The small-set upper bounds are related to the estimates of
Goldsheid and Sodin \cite[Theorem 4]{GS} for scalar and matrix
Schr\"odinger operators. For the scalar Anderson model Sodin
\cite[Theorem 1]{Sod} proves the infinite-measure conclusion for
positive allowed fractions of the Lyapunov exponent under the
density assumptions of that paper. His proof uses approximation
by eigenvalues. We work directly with cancellations in finite
products, using the finite-scale theorem of Gorodetski and
Kleptsyn \cite[Theorem 1.19]{GK}.

There are three difficulties at logarithmic capacity. A whole
scale of exponentially small windows carries a self-energy which
need not tend to zero. The windows are distributed according to
$\rho$, which may be singular. Finally, prescribing the exact
lower exponent requires controlling times beyond the selected
one. We average measures from several scales, find elliptic words
in every parameter interval by a finite-dimensional unitary
argument, and impose successive restrictions on the possible
minima while keeping earlier ones. A formula for the growth at every time near a
cancellation, proved in Section~\ref{s:shape}, lets us use
whole intervals of a prescribed relative width.

We write $X\lesssim Y$ if $X\le C Y$ with a finite constant
independent of the scale, and $X\asymp Y$ for two such inequalities.
All statements with $o(n)$ below are uniform over the indicated
finite data at scale $n$. A dyadic integer is a power of two.

\section{Finite products}\label{s:input}

\subsection{Two inputs}

We record precisely what we use from \cite{GK}. First,
\cite[Theorem 4.5]{GK} gives, for each $\eps>0$, a $c>0$ such
that for every parameter and every fixed real unit vector $v$,
\begin{equation}\label{e:LD}
 \bP\{|\log\|T_n(a)v\|-n\lambda(a)|>\eps n\}\le e^{-cn}
\end{equation}
for all sufficiently large $n$. In particular this holds for the
operator norm, with a change of constants, by testing the two
coordinate vectors. The continuity and positivity used below
are the usual ones under the Furstenberg condition, as in
\cite[Remark 1.5]{GK}. Write
$\lambda_*=\min_J\lambda>0$.

Second, we use the following consequence of
\cite[Theorem 1.19, I--V]{GK}. Almost surely for all large $n$
we may take a list of distinct cells in the equal partition of
$J$ into $\lfloor\exp(n^{1/4})\rfloor$ intervals. Take closed
cells with disjoint interiors. Each listed cell $Q_i$ has an
integer $m_i\in[1,n]$ and a point $a_i\in Q_i$. The following
statements hold with errors $o(n)$.
\begin{enumerate}
\item Outside the listed cells, for every $k\le n$,
$\log\|T_k(a)\|=k\lambda(a)+o(n)$.
\item Throughout $Q_i$, with $m=m_i$,
\begin{align}
 \log\|T_k(a)\|&=k\lambda(a)+o(n) &&(k\le m),\notag\\
 \log\|T_{[m,k]}(a)\|&=(k-m)\lambda(a)+o(n) &&(m\le k\le n).
                                                   \label{e:pieces}
\end{align}
\item At $a_i$, for $m=m_i$ and $m\le k\le n$,
\begin{equation}\label{e:cancel}
                  \log\|T_k(a_i)\|=|k-2m|\lambda(a_i)+o(n).
\end{equation}
\item In the weak topology of finite measures,
\begin{equation}\label{e:distrib}
       \frac1n\sum_i\delta_{(m_i/n,a_i)}
                 \ \Longrightarrow\ \Leb|_{[0,1]}\otimes\rho .
\end{equation}
\end{enumerate}
Here $\Leb$ is length. For each fixed tolerance the failure
probabilities in that theorem are summable. Take tolerances
decreasing to zero sufficiently slowly, or apply Borel--Cantelli
and diagonalize. The partition count may equivalently be rounded
as in \cite{GK}. We use only its mesh $\asymp e^{-n^{1/4}}$.
No quantitative rate of convergence in \eqref{e:distrib} is
assumed. We will use probability estimates for fixed tests of the
products themselves, so no random selection of these lists is
needed.

\subsection{All subsegments and derivatives}

Almost surely one also has
\begin{equation}\label{e:uniform}
 \|T_{[i,j]}(a)\|+\|T_{[i,j]}'(a)\|
       \le \exp((j-i)\lambda(a)+o(n))
           \quad(a\in J,\ 0\le i\le j\le n).
\end{equation}
Here is a proof. For an integer $l$ the log norms of successive
disjoint length $l$ blocks are i.i.d.\ continuous functions with
a deterministic Lipschitz bound depending on $l$. Their
centred partial sums divided by the number of blocks tend
uniformly to zero by the strong law on a dense countable set.
The maximum of the absolute partial sums up to time $n$ in
blocks is $o(n)$ as well. Subtract two partial sums and discard
at most two incomplete blocks to get the upper bound on all
segments, first with $\EE\log\|T_l(a)\|/l$ in place of $\lambda(a)$.
These expectations converge uniformly to $\lambda$ by
\eqref{e:LD} and boundedness of the letters. This proves the
norm assertion. Differentiating one factor at a time gives the
derivative bound by the same segment estimates.

We also use the deterministic bound, with a fixed $C_0>1$,
\begin{equation}\label{e:crude}
        \|T_k(a)\|+\|T_k'(a)\|\le e^{C_0 k}\quad(k\ge1).
\end{equation}
In particular for $a,b$ at distance $\le e^{-2C_0 H}$ and
$1\le k\le H$, we have $|u_k(a)-u_k(b)|=o(1)$ uniformly
as $H\to\infty$. This uses $\|T_k\|\ge1$ and the continuity of
$\lambda$.

\section{Rotation and counting crossings}\label{s:rot}

Use $\bbS=\R/\Z$ for the real projective line, by sending $x$
to the line of angle $\pi x$. For one letter let $f_a$ be its
projective action. Choose increasing lifts $\wt f_a$ continuous
in the parameter, with displacement bounded uniformly. One can
fix the lift at the left endpoint by the value at zero and then
continue it. All these choices are measurable. Write $F_{n,a}$
for the composition of the $n$ lifts, in product order. By
\eqref{e:speed} the derivative of a one-letter lift with respect
to $a$ is at least $\delta/\pi$. Its derivative in $x$ is
$\|A(a)v_x\|^{-2}$ for a unit vector $v_x$ on the line $x$.
Both derivatives are uniformly bounded.

\subsection{The exact mean}

For each $a$ let $\nu_a$ and $\check\nu_a$ be the stationary
probabilities for the forward and inverse letter laws on $\bbS$.
They are atomless, unique and weakly continuous in $a$. For
clarity, stationary laws exist by averaging iterates on a compact
space. The atoms of maximal mass, if any, would form a nonempty
finite invariant set, by stationarity and passage to the support.
Uniqueness also follows directly by applying the same products to
two starting laws. For a matrix $G$ of large norm, all directions
except an arc of radius $\xi$ around its most contracted line
have images within $O_\xi(\|G\|^{-2})$ of one line. This follows
from the singular values $\|G\|,\|G\|^{-1}$. The exceptional mass
is uniformly small for either atomless law when $\xi$ is small.
The norms go to infinity in probability for either action, by
\eqref{e:LD}, reversal of the word and $\|G^{-1}\|=\|G\|$.
Thus two stationary laws agree. A subsequential limit at a
varying parameter is stationary at the limit parameter. These
facts also give
\begin{equation}\label{e:noatom}
 \lim_{r\downarrow0}\sup_{a,x}
              (\nu_a+\check\nu_a)(B(x,r))=0 .
\end{equation}

Define
\[
  \Rot(a)=\int\EE(\wt f_a(x)-x)\dd\nu_a(x),
      \qquad \rho([a,b])=\Rot(b)-\Rot(a)\quad(a<b).
\]
Indeed the mean displacement in $n$ steps with a stationary
initial phase is $n\Rot(a)$. The oscillation of the displacement
of any degree-one increasing lift is at most one. Thus
\begin{equation}\label{e:mean}
            |\EE(F_{n,a}(x)-x)-n\Rot(a)|\le1 .
\end{equation}
This identifies the usual rotation number (also by bounded
convergence from the almost sure definition in \cite{GK}).
It is continuous and nondecreasing. A different normalization of
the initial lifts changes it only by a constant.

For a fixed word, and $a<b$ in $J$, put
\begin{align}
 N_n([a,b];x,y)&=
   \#\{j\in\Z:F_{n,a}(x)<y+j\le F_{n,b}(x)\},\notag\\
 Z_n([a,b])&=\int N_n([a,b];x,y)\dd\nu_a(x)\dd\check\nu_b(y).
                                                 \label{e:cross}
\end{align}
Real lifts of the arguments may be chosen arbitrarily. The
count is the number of crossings in parameter, excluding the
left endpoint, since the angle is strictly increasing.

For a block of $n$ letters the following mean is the
rotation increment formula of Duarte, Gorodetski and
Kleptsyn \cite[Theorem 2.4]{DGK}. We give the short argument
in counting form. See also Han \cite[Lemma 2.3 and
Proposition 2.5]{Han} for the inverse stationary phase and
its exact drift in the Anderson model.

\begin{lemma}\label{l:count}
For every interval $I=[a,b]$ and every $n$,
\begin{equation}\label{e:meanZ}
                              \EE Z_n(I)=n\rho(I).
\end{equation}
For every realization, with $\Delta_n(I,x)=F_{n,b}(x)-F_{n,a}(x)$,
\begin{equation}\label{e:compare}
         |Z_n(I)-\Delta_n(I,x)|\le3\quad\text{for all }x .
\end{equation}
\end{lemma}
\begin{proof}
Let $W$ be the continuous nondecreasing degree-one lift of the
cumulative distribution of $\check\nu_b$, extended by periods
with $W(t+1)=W(t)+1$. The inner integral in \eqref{e:cross},
in $y$, is $W(F_{n,b}(x))-W(F_{n,a}(x))$.
Inverse stationarity gives
\[
           \EE W(\wt f_b(t))= W(t)+c .
\]
To see this, take differences over an arc, whose image has
expected $\check\nu_b$-mass equal to its initial mass. Integration
against $\nu_b$ gives $c=\Rot(b)$, since $W(t)-t$ is periodic.
Iterate this identity and use forward stationarity at $a$ to
integrate $W(F_{n,a}(x))-W(x)$ in expectation against $\nu_a$.
This proves \eqref{e:meanZ}. The integer count differs by at most
one from the increment for the same starting phase, and changing
that phase costs at most two, giving \eqref{e:compare}.
\end{proof}

We use \eqref{e:meanZ} on the components of deterministic open
sets as well, taking the interval closures and summing. The
endpoint conventions make no difference in the integral.
The two endpoint laws can vary from one component to another.

\subsection{Cancellation forces a crossing}

\begin{lemma}\label{l:force}
There are constants $C,c>0$ such that the following holds at
every interior parameter $p$. Suppose $T_n=BA$ at $p$, where
$A,B$ are nonempty consecutive products in that order, and
\begin{equation}\label{e:ratio}
                 \frac{\|BA\|}{\|A\|\|B\|}\le d
\end{equation}
for sufficiently small $d>0$. In the interval
$[p-Cd,p+Cd]$, if contained in $J$, a set of phase pairs
of measure at least $c$ has a crossing in the interior.
The lower bound on the measure holds for \emph{every}
$\nu_a\otimes\check\nu_b$, $a,b\in J$.
\end{lemma}
\begin{proof}
Exclude a fixed small arc around the most contracted line of
$A$ in the first variable and of $B^{-1}$ in the second, at $p$.
By \eqref{e:noatom} the remaining pairs have uniformly positive
measure. For unit representatives $x,y$ of such a pair the sine
of the projective angle at the cut is
\[
  \frac{|\det(Ax,B^{-1}y)|}{\|Ax\|\|B^{-1}y\|}
       =\frac{|\det(BAx,y)|}{\|Ax\|\|B^{-1}y\|}\lesssim d .
\]
As the parameter increases, the forward angle of $Ax$
increases with speed at least $\delta/\pi$ in circle units.
The inverse angle of $B^{-1}y$ decreases, by the inverse
function rule. The difference of lifts must therefore hit an
integer within distance $Cd$, and this is a crossing of the
full product.
\end{proof}

\section{Deviations and their distribution}\label{s:count}

\subsection{Short arcs and repeated crossings}

There are $C,\beta>0$ such that
\begin{equation}\label{e:arc}
 \EE(F_{k,a}(x+r)-F_{k,a}(x))\le C r^\beta
                \quad(0<r\le1,\ k\ge0,\ a\in J),
\end{equation}
with $F_{0,a}$ the identity.
To prove this take a common Lipschitz bound $L>1$ in phase
and $l=\lfloor\log(1/r)/(2\log L)\rfloor$.
Up to time $l$ the increment is at most $\sqrt r$. Except with
probability $O(e^{-cl})$, both endpoint vectors have norm at
least $e^{j\lambda_*/2}$ after the first $j$ factors for every
$j\ge l$, by \eqref{e:LD}. Hence the distances modulo one of
the two images are $O(e^{-j\lambda_*})$ at all these times by
preservation of determinants. For $r$ small the \emph{lifted}
increments remain small too. Their next value is at most $L$
times the current one, so they cannot pass from near zero to
near one. On the exceptional event use the bound one. This
proves \eqref{e:arc} for a sufficiently small exponent.

Replace the letters at $a$ by those at $b$, one by one.
The change of lift just after the replaced letter is at most
$C|a-b|$ and is propagated by an independent common suffix.
Apply \eqref{e:arc}, then \eqref{e:mean}, to get
\begin{equation}\label{e:delta}
        \EE\Delta_k(I,x)\lesssim k |I|^\beta,\qquad
        \rho(I)\lesssim |I|^\beta .
\end{equation}
We also have directly from \eqref{e:mean}
\begin{equation}\label{e:delta2}
    \EE\Delta_j(I,x)\le n\rho(I)+2\quad(1\le j\le n).
\end{equation}

Suppose $B$ is a bound for the mean increments up to time $n$,
uniformly in the initial phase. For integers $l,p\ge1$ we have
\begin{equation}\label{e:repeat}
    \bP\{\Delta_n(I,x)\ge p(l+C_1)\}\le (B/l)^p
\end{equation}
with a fixed integer $C_1$. Stop the first time the increment
reaches $l$. It stays at least $l$ thereafter by monotonicity
and integer translation equivariance. At that first time it
is at most $l+C_1$ by the same properties and the uniform
parameter variation of a single letter. The chance of stopping
is at most $B/l$. At stopping, bound the upper phase by the
lower phase plus the integer $l+C_1$. Restarting from the lower
phase with the independent remaining letters proves
\eqref{e:repeat} by induction.

\subsection{Macroscopic deviations}

Fix $0<\alpha<\alpha'<\infty$ and $0<b<1$. Put
\[
 D_n=\{p\in J: \exists k\in[\alpha n,\alpha' n]\cap\N,\
                                        u_k(p)\le b\}.
\]
Take $N=\lceil\alpha'n\rceil$. For all large $n$, every
$p\in D_n$ satisfies
\begin{equation}\label{e:long}
       \log\|T_N(p)\|\le N\lambda(p)-(1-b)\alpha n\lambda_*+o(n)
\end{equation}
by \eqref{e:uniform}. It is thus in a listed cell for time $N$.
By \eqref{e:pieces} there is a nontrivial cut with ratio in
\eqref{e:ratio} at most $e^{-\kappa n}$ for a fixed $\kappa>0$.

Use an equal grid on $J$ of mesh comparable to
$r_n=e^{-\kappa n/2}$ and mark the cells meeting $D_n$.
Except for the two end cells, each marked cell $Q$ forces
a fixed positive contribution to $Z_N(3Q)$ by
Lemma~\ref{l:force}, using the concentric triple $3Q\subset J$.
For a collection of such cells within a larger interval containing
the triples, take the \emph{same} endpoint laws on the larger
interval for every crossing count. This is allowed by the lemma.
Integrating the sum of the counts, the bounded overlap of triples
gives a bound by a constant times the crossing integral on that
larger interval. In particular the total number of marks is at most
\begin{equation}\label{e:total}
                         C(1+Z_N(J))=O(n),
\end{equation}
by \eqref{e:compare} and bounded displacements. The grid,
unlike the partition in \eqref{e:pieces}, has exponentially
small mesh in $n$.

For dyadic $n$ the cost of these covers is summable for every
nondecreasing gauge $h$ with $\sum_j h(e^{-j})<\infty$.
Indeed, for any finite nonnegative nonincreasing function $g$
and $c>0$, geometric grouping gives
\begin{equation}\label{e:condense}
 \sum_{k\ge0} 2^k g(c2^k)<\infty
       \quad\Longleftrightarrow\quad \sum_{j\ge1}g(j)<\infty .
\end{equation}
Use $\alpha=1$, $\alpha'=2$ and countably many $b$ tending
to one. This proves Theorem~\ref{t:gauge}(i) and the
measure assertion in Theorem~\ref{t:energy}(i). On a set
of diameter $r$ every probability has energy at least
$P(t(r))$. Subadditivity, recalled in Section~\ref{s:average},
gives the capacity assertion as well.

\subsection{Separation of slow times}\label{s:gaps}

There is an exponential version of noncoincidence. Use any
$\beta>0$ for which $\rho(I)\lesssim |I|^\beta$ on $J$.
Fix $0\le b<1$ and $0<\gamma<\beta(1-b)\lambda_*$.

\begin{proposition}\label{p:gaps}
Almost surely, for all sufficiently large $k$ there are no
parameters with $u_k^{(s)}\le b$ and $u_l^{(s')}\le b$,
\begin{enumerate}
\item for two distinct fixed samples if $k\le l\le e^{\gamma k}$,
\item for the same sample if $Bk\le l\le e^{\gamma k}$, for
any fixed $B>(1+b)/(1-b)$.
\end{enumerate}
\end{proposition}
\begin{proof}
Choose $\gamma/\beta<\chi<(1-b)\lambda_*$.
Mark the cells of mesh comparable to $r=e^{-\chi k}$ that meet
$\{u_k^{(s)}\le b\}$. There are eventually at most $Ck$ of
them by the argument of \eqref{e:total} applied directly at
time $k$. Indeed the ratio at the cut is at most
$e^{-(1-b)k\lambda_*+o(k)}$. The end cells are eventually
unmarked. At each endpoint the norm is $e^{k\lambda+o(k)}$
almost surely, and its relative change on the end cell is at
most $e^{-\chi k+o(k)}$ by \eqref{e:uniform}.

For the second test take an independent word, starting at zero
in the other sample in (i), or just after time $k$ in the same
sample in (ii). Consider dyadic windows $[M/2,M]$ containing
the second time $l$, with $M\ge Lk$ for a sufficiently large
fixed $L$. In case (i) the word up to $M$ has deficit in log
norm at least
$(1-b)M\lambda_*/2-o(M)$ by \eqref{e:uniform}. In case (ii)
the word from $k$ to $M$ has deficit relative to
$(M-k)\lambda$ at least
\[
             \big((1-b)M/2-2k\big)\lambda_*-o(M).
\]
Indeed remove the prefix at cost at most $k\lambda+o(M)$ and
then append the suffix. Uniformly for all these windows, the
two-piece estimates of Section~\ref{s:input} hold also on the
shifted words. For any fixed tolerance, the failure probability
from \cite[Theorem 1.19]{GK} for length $m$ is bounded by
$\exp(-c m^{1/4})$, which is summable even after allowing
$O(M)$ starting positions with length comparable to $M$.
Thus in either case a cut forces a crossing in $3Q$ for any
first mark $Q$ containing the common parameter, for large
enough $L$.

Keep at most the first $Ck$ interior marks, using the deterministic
constant above. This is a measurable function of the first $k$
letters by continuity and compactness of the tests. Conditional
on these letters the probability of the required crossing
integral being bounded below on some such $3Q$ is at most
$C' k M r^\beta$ by \eqref{e:meanZ}. The sum over dyadic
$M\le2e^{\gamma k}$ and over $k$ is finite.

It remains to treat $l\le Lk$. Use the same argument with
a possibly coarser mesh $e^{-\chi' k}$. In (i) append up
to $\lceil Lk\rceil$ in the second sample. In (ii) use the
word from $k$ to $\lceil Lk\rceil$ and now remove the first
$k$ letters at cost at most $bk\lambda$. Its deficit is at
least $((1-b)B-(1+b))k\lambda_*-o(k)$. In both cases there
is a positive $\chi'<\chi$ small enough to force the crossing.
The probability bound $O(k^2 e^{-\beta\chi' k})$ suffices.
All implications from growth to crossings are needed only
eventually on a common probability-one event. This proves
the proposition.
\end{proof}

Use countably many rational choices and all pairs of samples.
This gives the assertion about comparable times in
Theorem~\ref{t:joint}(i). The one-letter bounds give $|u_{k+1}-u_k|=O(1/k)$ uniformly.
Each single coordinate therefore has every value between its
lower limit and one as a subsequential limit. Along any
subsequence with one coordinate converging to a value below
one, all the other coordinates tend to one by what we just
proved and the common upper limits. The point $\mathbf1$
belongs by closure, or directly if every coordinate converges.
This gives \eqref{e:axes}.
\hfill$\square$

\subsection{Counting centres at intermediate scales}

Fix $[c,d]\subset(0,1/2)$ of positive length.
Keep the centres of \eqref{e:distrib} with $m_i/n\in[c,d]$,
and let $\sigma_n=n^{-1}\sum_i\delta_{a_i}$ be the resulting
measure. Thus $\sigma_n\Rightarrow(d-c)\rho$. Almost surely
there is a $b_0>0$ such that
\begin{equation}\label{e:centres}
                   \sigma_n(B(x,r))\le C(r^{b_0}+1/n)
                      \quad(n\text{ large},\ x\in\R,\ r>0).
\end{equation}
This holds with the same constants when the test points are
moved anywhere within their cells.

Indeed the ratio at every such centre for the cut at $m_i$ is at
most $e^{-\kappa n}$ for some $\kappa>0$ by
\eqref{e:pieces}--\eqref{e:cancel}. The crossing intervals of
radius $C e^{-\kappa n}$ have overlap at most two since the
partition mesh is comparable to $e^{-n^{1/4}}$. The two boundary
cells may be set aside. For an interval $I$ the number of
centres in it is therefore at most
\begin{equation}\label{e:localcount}
                    C(1+\Delta_n(I^+,0)),
\end{equation}
where $I^+$ is enlarged on both sides by two partition meshes
and intersected with $J$. Use one choice of endpoint laws on
$I^+$ and \eqref{e:compare}. The allowance covers moving the
centres as well.

Choose an integer $A>2/\beta$. For a grid of mesh comparable
to $n^{-A}$ use \eqref{e:delta} and \eqref{e:repeat} with $l=1$
on the enlarged cells. For fixed $p$ sufficiently large, the
probability that any of the bounds on this grid exceeds a
suitable constant is at most $C_p n^A(n^{1-A\beta})^p$,
summable in $n$. This proves \eqref{e:centres} at and below
that mesh.

For larger scales round outwards to grid endpoints.
Almost surely on all intervals with these endpoints, eventually
\begin{equation}\label{e:az}
               \Delta_n(I,0)\le n\rho(I)+2+n^{2/3}.
\end{equation}
Changing a single letter changes each final lift by at most
a fixed integer, by bounded displacement and translation
equivariance of the remaining product. The bounded differences
inequality gives a failure probability at most
$2\exp(-c' n^{1/3})$ per interval by \eqref{e:delta2}. This
suffices for polynomially many intervals. Together with
\eqref{e:delta} and \eqref{e:localcount} it gives
\eqref{e:centres} with $b_0\le\min(\beta,1/(3A))$.

\section{All possible time profiles}\label{s:paths}

\subsection{An inequality at a cut}

Let $P,R$ be two successive matrices of determinant one.
For every vector $v$ at the cut we have
\begin{equation}\label{e:peak}
              \|RP\|\,|v|\le \|P\|\,|Rv|+\|R\|\,|P^{-1}v| .
\end{equation}
For $v\ne0$ insert the resolution of the identity along
$e=v/|v|$ and its perpendicular $e^\perp$ between the matrices.
The first term costs $\|P\|\,|Re|$ and the second at most
$\|R\|\,|P^*e^\perp|$. Now $|P^*e^\perp|=|P^{-1}e|$ by
area preservation.

Put $g_k=\log\|T_k\|/\lambda$ at the current parameter.
Take $m$ to be the cut in the cell from Section~\ref{s:input},
or $N$ on an ordinary cell, at horizon $N$. Let $\Delta$
be $N-g_N$ clipped to $[0,2\min(m,N-m)]$. The clipping costs
$o(N)$ uniformly, since $|N-2m|-o(N)\le g_N\le N+o(N)$
by the two arm lengths and their inverse norms.
We claim that, uniformly in \emph{every} parameter and $k\le N$,
\begin{equation}\label{e:allshape}
               g_k=\min\{k,\max(2m-k,k-\Delta)\}+o(N).
\end{equation}
Up to $m$ this is regular growth. For $k\ge m$ use
$P=T_{[m,k]}$, $R=T_{[k,N]}$, and $v=T_k x$ in
\eqref{e:peak}, then take the supremum over unit $x$:
\[
                   \|RP\|\,\|T_k\|
               \le \|P\|\,\|T_N\|+\|R\|\,\|T_m\| .
\]
Since $\log\|RP\|=(N-m)\lambda+o(N)$, the two terms after
division give $k-\Delta$ and $2m-k$ as upper bounds in the
maximum, by \eqref{e:uniform}. For the reverse use
$\|T_N\|\le\|R\|\|T_k\|$ and
$\|T_m\|\le\|P\|\|T_k\|$.

\subsection{Compact limits}

The paths $X_N$ start at zero and have bounded slopes, by
the one-letter bounds. Their sequences are relatively compact
in the indicated topology, also for countably many samples.
On $[0,L]$ for any positive integer $L$, apply \eqref{e:allshape}
at horizon $LN$. Any limit on this interval has the form
\[
              \min(t,\max(2a-t,t-d)),\quad
               0\le a\le L,\quad 0\le d\le 2\min(a,L-a)
\]
by passing to a subsequence for $m/N,\Delta/N$. If the limit
is below $t_*$ at some $t_*>0$, then on every window with
$L>2t_*$ we have $a<t_*$ and $d>0$. Both corners are visible
since $a+d/2\le2a<L$. They determine $a,d$ uniquely. This gives
\eqref{e:model} on the entire half-line, with
$y=a+d/2$ and $q=1-d/y$.

A change of $N$ to $\lfloor cN\rfloor$ for fixed $c>0$
changes the limiting function $X(t)$ to $X(ct)/c$.
Hence all $y>0$ occur once a depth $q$ occurs. By
Theorem~\ref{t:joint}(i) two samples cannot have nonidentity
limits on a common subsequence. The all-identity limit follows
by closure, letting $y$ tend to infinity if necessary.
Closure also proves that the sets $F_s(a)$ in Section~1 are
closed. Each minimum is the corresponding lower limit, by
taking subsequences and evaluating at time one. This proves
Theorem~\ref{t:profiles}(i).

For the proportions in part (ii), a nontrivial limit with
$q\le b$ gives the length of the intersection of $[0,1]$ with
\begin{equation}\label{e:below}
           \left[\frac{(1+q)y}{1+b},\frac{(1-q)y}{1-b}\right].
\end{equation}
Indeed on every interval bounded away from zero we have
uniform convergence of the normalized ratios, and the boundary
values occur at only finitely many times. The other limits
give length zero. The maximum occurs for $q=\ell$ and right
endpoint one when $\ell<b$, giving \eqref{e:proportion}.
Consecutive proportions differ by $o(1)$, proving (ii).

\subsection{Detecting the prescribed depths}\label{s:detect}

For a closed $F\subset[0,1]$ containing one, put
\begin{equation}\label{e:detector}
       r_k=u_k-\min_{\lceil k/2\rceil\le j\le2k} u_j,\qquad
       D_k(F)=(\dist(u_k,F)-r_k)_+ .
\end{equation}
These are continuous functions of the parameter. Then, for
a fixed sample,
\begin{align}
    F_s(a)\subset F
           &\quad\Longleftrightarrow\quad D_k(F)\longrightarrow0 ,
                                                       \label{e:exclude}\\
    q\in F_s(a)
           &\quad\Longleftrightarrow\quad
                   \liminf_k (|u_k-q|+r_k)=0
                    \qquad(0\le q<1).                   \label{e:include}
\end{align}
Here $u_k,r_k$ are taken in sample $s$. To prove this, use time
scale $N=k$ along a convergent subsequence. For the limiting
ratio $v(t)=X(t)/t$ we have
$r_k\to r=v(1)-\min_{[1/2,2]}v$. If $X=C_{q,y}$ and
$1/2\le y\le2$, then $r=v(1)-q$. If $y<1/2$, then
$r=1-v(1)$ on the recovery branch. If $y>2$, then $v(1)=1$.
Consequently in all cases
\begin{equation}\label{e:detbound}
                     (\dist(v(1),F)-r)_+\le\dist(q,F).
\end{equation}
For the identity the left side is zero. Conversely scale
each nontrivial profile to $y=1$, where $r=0$.
Finally $r=0$ with $v(1)<1$ is possible only at this minimum.
This proves both tests. It also expresses the exact prescriptions
as Borel conditions, using a countable dense list of desired
depths.

\section{Averaging at the critical energy}\label{s:average}

\subsection{Basic estimates}

For a Borel set the supremum in \eqref{e:cap} is unchanged if one
uses all probabilities carried by it. Restrict to compact sets
with mass tending to one and normalize. This also gives weak
approximation with convergence of energies for a finite-energy
law. For countable subadditivity, distribute a probability on a
union among its Borel pieces $E_i$, using disjoint differences.
If the resulting masses are $p_i$, its energy is at least
\[
            \sum_{p_i>0}p_i^2/\cp_P(E_i)
                         \ \ge\ 1\big/\sum_i\cp_P(E_i).
\]
This uses positivity, with the usual infinite-energy convention
for a positive mass on a set of zero capacity.

We will also use that a compact support of a finite-energy
probability has infinite $\cH^{h_P}$-measure. In fact, for
$\mu$-almost every $x$, integration on the shrinking ball at
$x$ gives $\mu(B(x,r))/h_P(r)\to0$. More precisely, on a set
of mass at least $1/2$ the integral of the kernel on the closed
$r_0$-ball about $x$ is less than any prescribed $\epsilon>0$,
for sufficiently small $r_0$. For a covering set of diameter
$r\le r_0$ meeting this part, use such an $x$ in the set.
The mass of the covering set is at most $\epsilon h_P(r)$,
using outer measure if needed. Let $\epsilon$ decrease to zero.

Write $P_T=\min(P,P(T))$ and denote the corresponding truncated
energy by $I_{P_T}$. Its kernel is continuous, with value $P(T)$
on the diagonal. Thus energy is lower semicontinuous and its
tail for two probabilities $\mu,\nu$ has the representation
\begin{equation}\label{e:tail}
 R_T(\mu,\nu)=
   \int_{(T,\infty)}(\mu\otimes\nu)\{|x-y|\le e^{-t}\}\dd P(t).
\end{equation}
Here and below $\dd P$ denotes Stieltjes measure.
For $\mu=\nu$ this is $I_P(\mu)-I_{P_T}(\mu)$.

Finite-energy probabilities may be approximated weakly and in
energy by bounded densities, with support in any prescribed open
neighbourhood. For use even without doubling, put
$Q_\mu(r)=(\mu\otimes\mu)\{|x-y|\le r\}$. For fixed $L\ge1$,
\begin{equation}\label{e:neighbour}
                       Q_\mu(Lr)\le C_L Q_\mu(r).
\end{equation}
Indeed, an equal grid of mesh $r$ gives a lower bound by the
sum of the squared cell masses on the right. The left counts
only boundedly many neighbours per cell, so use $2xy\le x^2+y^2$.
For convolution with uniform probability on $[-d,d]$, the new
pair count at radius $r\ge d$ is at most $Q_\mu(3r)$. For
$r<d$ it is at most $C(r/d)Q_\mu(3d)\lesssim Q_\mu(r)$, by
subdividing the grid of mesh $d$ into $\lceil d/r\rceil$ parts
and using Cauchy--Schwarz. Hence the tails are uniformly small
by \eqref{e:tail}. Apply this to compact restrictions in the
interior. Endpoints have zero mass.

\subsection{Combining scales}

We use the following estimate repeatedly. In its first case
put $L(t)=P(t)$ and in its second case $L(t)=B(t)$ from
\eqref{e:B}. The constants in the hypotheses are fixed over
the sequence, although they may depend on a chosen parameter
patch or a chosen input law.

\begin{lemma}\label{l:average}
Let $\mu_n$ be probabilities on $J$ indexed by some dyadic
integers $n$. Assume one of the following two bounds for all
$x$ and $t\ge0$.
\begin{enumerate}
\item $\log P(t)=o(t)$ and for fixed $a,b>0$,
\begin{equation}\label{e:kind1}
 \mu_n(B(x,e^{-t}))\le C(e^{-bt}+n^{-1}\one_{\{t\le an\}}).
\end{equation}
\item The kernel is locally integrable and for a fixed $a>0$,
\begin{equation}\label{e:kind2}
 \mu_n(B(x,e^{-t}))\le C\min(e^{-t}+n^{-1},e^{an-t}).
\end{equation}
\end{enumerate}
Fix $A>a$. Suppose
\[
                   \sum_n w_n=\infty,\qquad w_n=n/L(An)
\]
over the indicated indices. Take finite weighted averages
$\sigma=\sum_n w_n\mu_n/W$, $W=\sum_n w_n$, using the same
finite collection in both sums. As the least selected index
and $W$ tend to infinity, along any subsequence converging
weakly one also has convergence of energies to the finite
energy of the limiting law.
\end{lemma}
\begin{proof}
All small ball bounds may be used for closed balls by taking
limits from above. For $n\le m$, use the bound for $\mu_m$
in \eqref{e:tail} up to $An$, and that for $\mu_n$ beyond
$An$. This gives in both cases
\begin{equation}\label{e:pair}
  R_T(\mu_n,\mu_m)
     \le o_T(1)+C'\big(L(An)/m+e^{-(A-a)n}L(An)\big).
\end{equation}
In (i) the last term can be dropped since
$\int_T^\infty e^{-bt}\dd P(t)\to0$. In (ii) the contribution
from $e^{-t}$ is uniformly small, and for the very small radii use
\[
 e^{an}\int_{An}^\infty e^{-t}\dd P(t)
              =e^{-(A-a)n}(B(An)-P(An)).
\]
These integral statements follow by Tonelli's theorem.

For each $m$, $\sum_{n\le m}w_n L(An)/m\le2$ by the dyadic
spacing. Also $\sum_n w_n e^{-(A-a)n}L(An)$ is bounded.
After multiplication by $w_m$, summation, symmetry and division
by $W^2$, the tail of the average is at most $o_T(1)+O(1/W)$.
Convergence for $P_T$ proves the assertion.
\end{proof}

When all sufficiently large dyadic indices are present, the
divergence hypothesis is exactly the one in the corresponding
theorem by \eqref{e:condense}. In (ii) use that
$B(t)=\int_0^\infty e^{-s}P(t+s)\dd s$ is nondecreasing.
The estimate at $An$ allows very rapid increases of the profile.
In particular there is no comparison of $P$ at nearby arguments
in this argument.

\section{An elliptic word at every scale}\label{s:ell}

Let $\mathcal O$ be the union of the open sets on which a fixed
finite word of support paths has trace in $(-2,2)$. By second
countability a countable list of words suffices for this union.
The size of $\mathcal O$ will allow us to pass from the rotation
measure to the entire parameter interval. We need no lower
bound on the probability of a small neighbourhood of a word
whose length tends to infinity.

\begin{proposition}\label{p:window}
There are constants $C,D$ such that, for large $n$ and
$[a-C/n,a+C/n]\subset J$, some length $n$ word of support
paths has trace zero within $C/n$ of $a$. There is an interval
of length at least $e^{-Dn}$ in $\mathcal O$ within that
neighbourhood, after increasing $C$ if necessary.
\end{proposition}

\subsection{A localized approximate orbit}

First, for the one-parameter support at $a$ there can be no lower
bound
\begin{equation}\label{e:boundedbelow}
 \sum_{k\in\Z}|v_{k+1}-M_k v_k|^2
                     \ge c\sum_{k\in\Z}|v_k|^2,\qquad c>0,
\end{equation}
uniformly over finitely supported sequences of real two-vectors
and support letters $M_k$ at $a$. Otherwise follow any exact
orbit on $0,\ldots,2l$. Apply \eqref{e:boundedbelow} to its
restriction to each subinterval $[i,j]$, extended by zero.
It gives
\[
                 \sum_{k=i}^j |v_k|^2
                          \le C(|v_i|^2+|v_j|^2)
\]
with $C>1$ fixed. Choose a unit initial vector in a most
contracted direction for the full product. Then $|v_{2l}|\le1$.
By removing the two endpoints successively,
$|v_l|^2\le 2C(1-1/C)^l$. The first $l$ letters were arbitrary.
Their product has norm at least $1/|v_l|$ since its determinant
is one. This contradicts the last hypothesis of Section~1.
The same contradiction applies using evaluations of the support
paths, since each finite product extends by continuity to the
pointwise support.

Consequently at any prescribed large $n$ there are letters
$M_k=A_{k+1}(a)$, $0\le k<n$, and vectors $v_k$ with
$v_0=v_n=0$ such that
\begin{equation}\label{e:orbit}
    \sum_{k=0}^{n-1}|v_k|^2=1,\qquad
    \sum_{k=0}^{n-1}|v_{k+1}-M_kv_k|^2\le C_2/n^2 .
\end{equation}
To see this, start with a nonzero sequence whose quotient in
\eqref{e:boundedbelow} is at most $1/n^2$. Multiply it by
all integer translates of the tent
$w(k)=\max(0,1-|2k/n-1|)$. The sum of the squared norms is
multiplied by $\sum w(k)^2\asymp n$. The sum of the squared
errors is at most twice this factor times the old error plus
\[
           2\sup_k\|M_k\|^2\sum_k|w(k+1)-w(k)|^2
                                    \sum_k|v_k|^2
\]
using the old vectors. Since the difference sum is $O(1/n)$,
one translate gives the desired quotient. Shift and normalize.

\subsection{A unitary equation}

Complexify the two coordinates and write
\[
    p(v)=(v_1+i v_2)/\sqrt2,\qquad q(v)=(v_1-i v_2)/\sqrt2 .
\]
For a real matrix $M$ of determinant one define a linear map
$S(M)$ by
\begin{equation}\label{e:scatter}
      X=(p(v),q(Mv))\ \longmapsto\
      Y=(p(Mv),q(v)).
\end{equation}
The difference $|p(v)|^2-|q(v)|^2$ is preserved by $M$, by
the determinant identity for the real and imaginary parts of
$v$. Thus $|X|=|Y|$. In particular $|X|^2=(|v|^2+|Mv|^2)/2$,
the input coordinates are invertible and $S(M)$ is unitary.
For a letter varying in the parameter it is $C^1$. Keeping
$v$ fixed, with $u=Mv$, we have
\begin{align}
 \langle X,-i S^*S'X\rangle
 &=\operatorname{Im}(Y^*Y'-X^*X')\notag\\
 &=\operatorname{Re}(\overline{u_1}u'_2-\overline{u_2}u'_1)
                 \ge c_0 |X|^2 .\label{e:unitpositive}
\end{align}
Indeed \eqref{e:speed} applies separately to the real and
imaginary parts and the inverse matrices have uniformly bounded
norms. Inner products are linear in the second argument.

For the $n$ letters of \eqref{e:orbit} put
$S=\bigoplus_{k=0}^{n-1} S(A_{k+1})$ and $U=B^{-1}S$.
Here $B$ is the fixed unitary on input pairs defined by
\[
 (BX)_{k,1}=X_{k+1,1},\qquad (BX)_{k,2}=X_{k-1,2},
               \qquad X_n=iX_0,\quad X_{-1}=-iX_{n-1}.
\]
Thus $UX=X$ is exactly the equation
$v_{k+1}=A_{k+1}v_k$ with $v_n=i v_0$. Indeed the first
component matches $p$ and the second matches $q$ on each link,
including the twist at the last link. For the approximate orbit,
the squared norm of $SX-BX$ at $a$ is the sum of the squared
errors in \eqref{e:orbit}, since $p,q$ give unitary coordinates.
Also $|X|^2\ge1/2$. Hence the smallest singular value of $I-U(a)$
is $O(1/n)$, while $-iU^*U'\ge c_0 I$ throughout $J$.

\subsection{Finding trace zero}

If one is already an eigenvalue at $a$, use that parameter.
Otherwise choose a unit eigenvector $v$ of $U(a)$ with
eigenvalue $\omega$ closest to one. By unitarity
$|1-\omega|=O(1/n)$. On the interval about $a$ where $I-U$
is invertible, keep $v$ fixed and set
\[
       x=(I-U)^{-1}v,\quad y=Ux,\quad
       h=-\operatorname{Im}\langle v,x+y\rangle .
\]
This scalar Cayley transform avoids any choice of eigenvalue
branches away from $a$. We have $x-y=v$ and
$w=x'=y'$. Thus
\begin{equation}\label{e:cayley}
   h'=2\operatorname{Im}(\langle y,w\rangle-\langle x,w\rangle)
      =2\operatorname{Im}\langle Ux,U'x\rangle
      \ge 2c_0 |x|^2 \ge(c_0/2)(1+h^2).
\end{equation}
For the last inequality use $|x+y|^2+|v|^2=4|x|^2$.
At $a$ the ratio $(1+\omega)/(1-\omega)$ is purely imaginary,
so $|h(a)|=|1+\omega|/|1-\omega|\gtrsim n$.
Consequently $(\arctan h)'\ge c_0/2$. At the initial point the arctangent is
within $O(1/n)$ of one endpoint of $(-\pi/2,\pi/2)$. Thus
in one of the two directions the interval must end within
$C/n$ at a parameter with eigenvalue one. The real product
there has eigenvalue $i$ and determinant one, hence trace zero.
The bound \eqref{e:crude} gives the asserted elliptic interval.
This proves Proposition~\ref{p:window}.
\hfill$\square$

\section{From length to the rotation measure}\label{s:steer}

\subsection{A local polynomial lower bound}

Call an open interval $V$ regular here if there are constants
$c,D>0$ such that
\begin{equation}\label{e:lower}
                   \rho(I)\ge c |I|^D
                      \qquad(I\subset V\text{ an interval}).
\end{equation}
The constants may depend on $V$.

\begin{lemma}\label{l:steer}
Except for at most countably many points, $\mathcal O$ lies in
the union of regular intervals. In particular this union is
dense in $J$, and $\rho$ has full support.
\end{lemma}
\begin{proof}
For a fixed word, in any open interval of ellipticity the
rotation number of its projective action is locally strictly
increasing, using continuous lifts. In fact at a given parameter
conjugate the elliptic matrix by a real orientation-preserving
linear map to a rotation. In these fixed coordinates at neighbouring
larger parameters every phase moves by strictly more than the
initial translation, with an increase bounded below by a constant
times the parameter change. Iterate this inequality and do the
same to the left. Consequently the parameters with rational
rotation number in these intervals are countable. Use the
countable list from Section~\ref{s:ell}.

Fix $a$ with a word conjugate to an irrational rotation.
Its positive powers have dense orbits on the projective circle.
The inverse stationary measure at $a$ therefore has full support,
since its support is forward invariant under the inverse letters.
The product norms are unbounded at $a$ by \eqref{e:LD}.
For any unit vector one can first apply a positive power of
the elliptic word to put it as close as needed in direction to
the most contracted line of a chosen product of large norm.
The powers themselves are uniformly bounded at $a$.
Thus a finite word reduces the norm of the vector below $1/3$.
Its projective derivative is greater than nine there.

By continuity and compactness of the phase circle, on a small
parameter interval $V$ about $a$ there exist $d,p>0$ and an
integer $l$ with the following property. For any directed arc
of length less than $d$, one can choose a length at most $l$
such that with probability at least $p$ the corresponding
word has phase derivative at least two on the arc, uniformly
in the parameter in $V$. Indeed take finitely many neighbourhoods
of directions, each with its own positive-probability product
neighbourhood of support letters, and a Lebesgue number.
By weak continuity, after further shrinking $V$, every arc of
length $d$ has $\check\nu_v$-mass at least $p'>0$ for $v\in V$.
For this last assertion use finitely many smaller open arcs.

For $[u,v]\subset V$ and any starting phase, the first letter
gives a lift difference at least $\delta(v-u)/\pi$.
While the difference is less than $d$, apply the preceding
choice to the arc between the current lifts. The choices can be
made from a finite list, breaking ties by order. With conditional
probability at least $p$ the difference at least doubles, since
even at the lower parameter the arc is expanded and the higher
parameter only helps. Stop at the first success of reaching
$d$, abandoning the trial if a chosen word fails. In at most
$N=O(1+|\log(v-u)|)$ letters, the chance of reaching $d$ is
at least a fixed positive power of $v-u$, up to a constant.
The lifted arc upon success has integrated crossing count at
least $p'$ against $\check\nu_v$. Integrate also against $\nu_u$
and add over all possible stopping times using nonnegativity.
Lemma~\ref{l:count} gives, for some $c,D>0$,
\[
             c(v-u)^D\le\sum_{k=1}^N k\rho([u,v]).
\]
Absorbing the logarithmic factors by increasing $D$ proves
\eqref{e:lower}. Density follows from Proposition~\ref{p:window}.
\end{proof}

\subsection{Approximation inside regular intervals}

For the rest of the proof of Theorem~\ref{t:energy}(ii), fix
a profile with $\log P(t)=o(t)$ and $\sum 1/P(n)=\infty$.
Notice that for every $b>0$,
\begin{equation}\label{e:small}
                    \int_0^\infty e^{-bt}\dd P(t)<\infty .
\end{equation}

\begin{lemma}\label{l:initial}
For a relatively open $U\subset J$ and a finite-energy probability
carried by $U$, there is approximation by probabilities of bounded
density with respect to $\rho$ supported in compact subsets
of finite unions of regular intervals inside $U$.
\end{lemma}
\begin{proof}
First use Section~\ref{s:average} to start with a bounded
Lebesgue density of compact support in $U\cap\operatorname{int}J$.
Divide into cells of size $1/n$ and send the mass of each
occupied cell to normalized length on a closed interval in
$\mathcal O$ of length at least $e^{-Dn}$ at distance $O(1/n)$,
using Proposition~\ref{p:window}. The resulting laws converge
weakly to the given one. Their ball masses at radius $r$ are
$O(r+1/n)$ by the displacement, and also $O(e^{Dn}r)$ by
density. Thus \eqref{e:kind1} holds, for instance with $a>2D$
and $b=1/2$. Lemma~\ref{l:average}(i) on the dyadic scales
gives approximation by finite averages with bounded densities
on compact subsets of $\mathcal O\cap U$.

Restrict such a law to an interior compact subset of the union
of regular intervals with arbitrarily small loss, by
Lemma~\ref{l:steer}. Take a finite subcover. Divide again into
cells of size $1/n$. Use for each occupied cell the normalized
restriction of $\rho$ to a closed interval of size $1/n$ meeting
the cell and contained in one member of the subcover, possible
for large $n$. By \eqref{e:lower} the resulting density relative
to $\rho$ is at most $C n^D$ for some $D$. The ball masses
are now
\[
                 O\big(\min(r+1/n,n^D r^\beta)\big)
\]
by \eqref{e:delta}. This is bounded by a fixed positive power
of $r$ for $r\le1$, uniformly in $n$, as seen by splitting at
$r=n^{-A}$ for $A>2D/\beta$ sufficiently large. Thus the
energy tails are uniformly small by \eqref{e:small}, which
proves energy convergence. All operations can be performed on
compact subsets of the prescribed open region.
\end{proof}

\section{The shape of a cancellation}\label{s:shape}

There is a simple description of how growth changes when
the parameter is moved away from a centre. It will let us
prescribe a lower exponent even when the parameter has to
stay in a compact set of positive length with no interior.

Use centres $p=a_i$, $m=m_i$ of \eqref{e:distrib}, with
$m/n$ in a fixed compact subinterval of $(0,1/2)$.
Write $l=\lambda(p)$ and $t=\log(1/|a-p|)$, allowing
$t=+\infty$ at $p$.

\begin{proposition}\label{p:shape}
For every $\chi>0$, uniformly for $a\in J$ with $t\ge\chi n$
and $1\le k\le n$,
\begin{equation}\label{e:shape}
 \log\|T_k(a)\|=
 \begin{cases}
       kl+o(n),& k\le m,\\
       \max\{|k-2m|l,kl-t\}+o(n),& m\le k\le n .
 \end{cases}
\end{equation}
\end{proposition}
\begin{proof}
For a segment $P$ of length $j$ we have
$\|P(a)-P(p)\|$ at most $e^{jl-t+o(n)}$, by \eqref{e:uniform} and continuity
of $\lambda$. Thus all the regular growth estimates
\eqref{e:pieces} persist within this distance, even if one
leaves the original cell. This proves the first line and gives
the lower bound $|k-2m|l+o(n)$ in the second by taking both
ratios of the two norms at the cut. The upper bound follows
from \eqref{e:cancel} and the same derivative estimate applied
to $T_k$.

For the other lower bound it suffices to work along any
subsequence with $2ml-t\ge\epsilon n$ for a fixed $\epsilon>0$.
Indeed only in this case can the second entry of the maximum
improve the first by a positive fraction of $n$. Write $T_n=BA$
at the cut $m$. Take good unit directions $x,y$ as in
Lemma~\ref{l:force} at $p$. For the real lifts let
\[
        G(z)=\wt A_z(x)-\wt B_z^{-1}(y)
\]
using projective coordinates. The distance of $G(p)$ to an
integer is at most $e^{-2ml+o(n)}$ by \eqref{e:cancel} and
the determinant estimate. The variation of each lift on
$[p-e^{-\chi n},p+e^{-\chi n}]\cap J$ is $o(1)$, since the
relative changes of $Ax,B^{-1}y$ are $e^{-\chi n+o(n)}$.
Here inversion on $\SL$ is linear in the entries.
Since $G$ increases with speed bounded below,
$\dist(G(a),\Z)\gtrsim e^{-t}$. The determinant estimate
in the other direction now gives
\[
          \|T_n(a)\|\ge|\det(B_a A_a x,y)|
                        \gtrsim e^{-t}\|A_a\|\|B_a\| .
\]
Remove the suffix using \eqref{e:uniform} to get
$\log\|T_k(a)\|\ge kl-t-o(n)$, as required.
\end{proof}

In particular fix $0<q<1$ and put
\begin{equation}\label{e:ring}
     d_i=\exp\left(-2ml\frac{1-q}{1+q}\right),\qquad
                       L_i=[p+d_i,p+2d_i].
\end{equation}
We will only use this interval for centres in a compact
interior patch. For any $0<\delta_1<\inf m/n$ in the chosen band,
\begin{equation}\label{e:min}
  \min_{\delta_1 n\le k\le n} u_k(a)=q+o(1)
                           \qquad(a\in L_i).
\end{equation}
In fact the decreasing branch $2m/k-1$ meets the increasing
branch $1-t/(kl)$ at $k=m+t/(2l)=2m/(1+q)+O(1)$.
Rounding this time suffices. More precisely, suppose
$m/n\in[c,2c]$ with $c<1/8$. With
$k_i$ a nearest integer to $2m/(1+q)$, we have
\begin{align}
             |u_{k_i}(a)-q|+r_{k_i}(a)&=o(1),\notag\\
             D_k(F)(a)&\le\dist(q,F)+o(1)
                      \qquad(\delta_1 n\le k\le n/2).
                                                       \label{e:detlocal}
\end{align}
Indeed \eqref{e:shape} at distance \eqref{e:ring}, divided by
$n\lambda(a)$, agrees to $o(1)$ with $C_{q,y}(k/n)$ for
$y=2m/((1+q)n)$. Test on $[k/2,2k]$, rescaling by $k$,
and use \eqref{e:detbound}. The mesh error tends to zero
uniformly since $k/n\ge\delta_1$ and the model paths are
uniformly Lipschitz. For the first estimate $2k_i\le n$
eventually. The entire interval $L_i$ works.

We also record an estimate on a much smaller interval.
For each of these centres in a compact interior patch there
is a closed interval $I_i$ about $p$ of radius
$e^{-2ml+o(n)}$, such that a set of phase pairs of uniformly
positive measure under every $\nu_a\otimes\check\nu_b$ has
a crossing of the time $n$ product in its interior. This
follows from Lemma~\ref{l:force}. In particular $|I_i|=o(d_i)$.
On $I_i$ we have $u_{2m}=o(1)$ by \eqref{e:shape}.
The intervals have overlap at most two by the original
partition mesh. For any deterministic open set $G$ in the
interior of $J$, this gives
\begin{equation}\label{e:dom}
         \#\{i:\operatorname{int} I_i\subset G\}
          \le C\sum_{W\ {\rm component\ of}\ G} Z_n(\overline W),
   \qquad
  \EE\sum_W Z_n(\overline W)=n\rho(G).
\end{equation}
In each component use the same endpoint laws for all these
crossings. The inequality is pathwise whenever the estimates
apply. Only its right hand side is needed as a random variable.

\section{Selection of parameter intervals}\label{s:select}

We use two types of reference measure, both of the form
$\zeta=\rho|_K$ with $K$ compact in the interior of $J$ and
$\rho(K)>0$.
\begin{enumerate}
\item[(R)] $K$ is a finite union of nondegenerate closed
intervals, each contained in a regular interval of
Section~\ref{s:steer}.
\item[(A)] $K$ satisfies for some $M<\infty$
\begin{equation}\label{e:fineK}
        \rho(B(x,r))\le M r\qquad(x\in K,\ 0<r\le1).
\end{equation}
\end{enumerate}
In (A), $\zeta$ has bounded Lebesgue density, by centring the
estimate at a point of $K$ in a test interval. Whenever
$\rho|_I$ has a nonzero absolutely continuous part, there is
such a $K\subset I$, by differentiation and inner regularity.

\begin{proposition}\label{p:select}
Fix one sample, rational $0<c<1/4$, rational $0<q<1$ and
a sequence of finite nonnegative weights $w_n$ of divergent
sum on the dyadic integers. For each $\epsilon>0$, almost
surely there is a set of dyadic indices of infinite total
weight with finite positive measures $\tau_n$ on $K$ as follows.
\begin{enumerate}
\item They are supported on a finite union of the intervals
$L_i$ in \eqref{e:ring}, with $m_i/n\in[c,2c]$.
\item Every weak limit along indices tending to infinity is
dominated by $\zeta$, and
$\liminf_n\tau_n(K)\ge\zeta(K)-\epsilon$.
\item Uniformly on these indices, for $x\in\R$, $0<r\le1$,
\begin{equation}\label{e:selectball}
      \tau_n\le C e^{Dcn}\zeta,\qquad
      \tau_n(B(x,r))\le C(r^\gamma+1/n).
\end{equation}
Here $D>0$ depends only on $K$ and the model. We may take
$\gamma=b_0$ in (R) and $\gamma=1$ in (A).
\end{enumerate}
The masses are uniformly bounded. In (R) the construction
works on all sufficiently large dyadic indices, on the same
event for all $K,c,q,\epsilon$ and all weights.
\end{proposition}

\begin{proof}
Each surviving centre contributes
\[
                     \frac{1}{cn}\frac{\zeta|_{L_i}}{\zeta(L_i)} .
\]
The total mass is bounded by \eqref{e:distrib}. Any weak
limit is supported on $K$ and dominated by $\rho$, since we
take a sublist and move mass by uniformly vanishing distances.
It remains to ensure enough survivors, enough mass in each
$L_i$, and the ball bound.

\smallskip
\noindent\emph{Regular intervals.}
Use all centres with $p$ in the interior of $K$ and $L_i$ in
the same closed interval of the finite list as $p$. The
normalized count tends to $\rho(K)$ by \eqref{e:distrib},
since the boundaries have zero mass. Equations \eqref{e:lower}
and \eqref{e:ring} give $\rho(L_i)\ge C^{-1}e^{-Dcn}$
for some common $D$, using $m_i\le 2cn$ and bounded $\lambda$.
The coarse bound follows from \eqref{e:centres}, since
$2d_i$ is eventually smaller than a partition mesh.

\smallskip
\noindent\emph{Absolutely continuous restriction.}
Choose a compact $K'\subset K$, losing arbitrarily little
$\zeta$-mass, and constants $b,d_0>0$ such that
\[
       \zeta([x+5d/4,x+7d/4])\ge b d
                          \quad(x\in K',\ 0<d<d_0).
\]
This follows from differentiation at points of positive
density of $\zeta$, which have full $\zeta$-mass. The condition
can be tested at rational $d$ by continuity. Take open
neighbourhoods $U_0,U$ of $K$ with
$\overline U_0\subset U$ and $\overline U\subset\operatorname{int}J$.
Eventually at least $cn(\rho(K)-\epsilon/4)$ centres of the
band are in $U_0$, with $I_i\subset U$.

Keep only those among them with $I_i$ meeting $K'$.
For these $\zeta(L_i)\ge b d_i$ since $|I_i|=o(d_i)$.
In particular the first bound in \eqref{e:selectball} holds,
with $D=4\max_J\lambda$. By \eqref{e:dom} on $U\setminus K'$,
the number lost is eventually at most a measurable $X_n$ with
$\EE X_n\le C n \rho(U\setminus K')$.

Use an equal grid of mesh comparable to $1/n$. Assign each
remaining centre to a cell $Q$ containing its original
location. That cell is within $1/n$ of $K$ for large $n$.
For all such deterministic cells the count is eventually
bounded by $Y_Q=C(1+\Delta_n(Q',0))$ by \eqref{e:localcount},
where $Q'$ is enlarged on both sides by $2/n$ and clipped at $J$.
The constant is deterministic. These variables have a uniform
exponential tail since $n\rho(Q')$ is bounded by
\eqref{e:fineK}. Use \eqref{e:delta2}--\eqref{e:repeat} with
$l$ large and fixed. Discard the centres in cells with $Y_Q>Z$.
This loss is eventually at most
$Y_n=\sum_Q Y_Q\one_{\{Y_Q>Z\}}$ over the indicated cells, with
$\EE Y_n\le C_M n e^{-c_M Z}$. At most $Z$ surviving centres
per cell, moved by $o(1/n)$, give the required ball bound.

Finally, the probability that $X_n+Y_n>c\epsilon n/2$ is at most
\[
             \frac{2}{c\epsilon}
                  \big(C\rho(U\setminus K')+C_M e^{-c_M Z}\big).
\]
If the complementary indices have finite total weight, the
weighted proportion of the bad events up to a cutoff tends
to one. By Fatou's lemma the probability of this outcome is
at most the same bound. Let $\rho(U\setminus K')$ tend to
zero and $Z$ tend to infinity through countable choices.
Thus almost surely some fixed choices leave infinite total
weight with the required normalized count, even after discarding
any finite initial segment. No independence between scales
is required.
\end{proof}

In (A) we take one event for a chosen $K$ and chosen weights,
using all samples and countably many $c,q,\epsilon$ with
$\epsilon$ tending to zero. The weights used below do not
depend on the samples or on the desired lower exponents.

\section{Preserving the prescribed depths}\label{s:choose}

We prove the three divergent assertions by the same iteration.
Work on the events already obtained, including the
noncoincidence in Theorem~\ref{t:joint}(i) for every pair of
samples. It suffices there to have countably many rational
thresholds and time windows.

\subsection{Choice of weights}

Use one of the following tests with the reference measure $\zeta$.
In each case we assume the series in the relevant theorem diverges.
Take a fixed $a>D+1$ also larger than $2D/\beta$, with $D$
from Proposition~\ref{p:select}, and fix $A_0>a$.
\begin{enumerate}
\item[(R)] For the subexponential profiles of
Theorem~\ref{t:energy} use $w_n=n/P(A_0 n)$.
\item[(A)] For a kernel in Theorem~\ref{t:arbitrary}
use $w_n=n/B(A_0 n)$. For a gauge in Theorem~\ref{t:gauge}
use
\[
               H_n=h(e^{-A_0 n}),\qquad w_n=n(H_n-H_{2n}).
\]
\end{enumerate}
Here the letters (R) and (A) refer to the two choices of $K$.
In every case $\sum_n w_n=\infty$ on dyadic indices by
\eqref{e:condense}. For the gauge write $H_n$ as the sum of
the successive differences from $n$ onwards and interchange
the two nonnegative sums.

For use with a gauge, suppose $\mu_n$ are probabilities
satisfying \eqref{e:kind2} and $\sigma=\sum_n w_n\mu_n/W$ is
a finite average with $W=\sum_n w_n>0$. At sufficiently late
indices and sufficiently small $r$ one has
\begin{equation}\label{e:haverage}
                    \sigma(B(x,r))\le C' r+C' h(r)/W .
\end{equation}
Indeed for $e^{-A_0 n}\le r$ use the bound $C(r+1/n)$.
Summing $w_n/n$ from the first eligible dyadic index telescopes
to at most $h(r)$. For $e^{-A_0 n}>r$ use
$w_n e^{an}r\le n e^{-(A_0-a)n}h(r)$ by monotonicity
of $h(r)/r$. Notice $h(r)/r\to\infty$ by divergence.

\subsection{A common step}

Fix the list $\mathcal F$. A constraint is a triple
$(s,K_0,\delta)$ requiring
\begin{equation}\label{e:protect}
           D_k^{(s)}(F_s)\le\delta\quad(k\ge K_0),\qquad\delta>0 .
\end{equation}
It is a closed condition on the parameter.

\begin{lemma}\label{l:excursion}
Let $\mu$ be a probability with bounded density relative to
$\zeta$, with a finite list of constraints holding on
its support. Fix a sample $s_0$ and a rational $0<q<1$ with
$\dist(q,F_{s_0})<\delta$ for all constraints on $s_0$.
Given $\eta>0$ and $k_0$,
there is another probability $\sigma$ with bounded density
relative to $\zeta$, as close weakly to $\mu$ as desired,
with support in any prescribed open neighbourhood of $\supp\mu$.
Throughout the new support
\begin{enumerate}
\item all the listed constraints hold with $\delta$ replaced by
$\delta+\eta$,
\item one has $|u_k^{(s_0)}-q|+r_k^{(s_0)}<\eta$ at some $k\ge k_0$,
possibly depending on the point.
\end{enumerate}
For an energy test one can in addition take
$I_P(\sigma)\le I_P(\mu)+\eta$. For a gauge test one can take
\begin{equation}\label{e:oneside}
      \sigma(B(x,r))\le(1+\eta)\mu(B(x,r))+\eta h(r)
                             \qquad(x\in\R,\ 0<r\le1).
\end{equation}
\end{lemma}

\begin{proof}
Decrease $\eta$ if necessary so that $q+\eta<1$.
Violation of a constraint at a sufficiently late $k$ implies
$u_k^{(s)}<1-\delta$. Indeed $1\in F_s$, $r_k\ge0$, and
$u_k^{(s)}\le1+o(1)$ uniformly by \eqref{e:uniform}.
Thus for the finitely many old constraints
\begin{equation}\label{e:far}
 \rho\{\exists(s,K_0,\delta)\text{ on the list},\
   \exists k>n/2: D_k^{(s)}(F_s)>\delta\}\le C e^{-\xi n}
\end{equation}
for some $\xi>0$. Sum the dyadic covers of Section~\ref{s:count}
using \eqref{e:delta}, beginning at the window containing $n/2$.
With an empty list take $\xi=1$. Choose a rational
$0<c<1/8$ so small that $Dc<\xi/2$.

Fix a small loss allowance $\epsilon>0$.
Let $F$ be twice an upper bound on the density of $\mu$ and
use Proposition~\ref{p:select} on sample $s_0$ with mass error
less than $\epsilon/F$. We will use
\[
                              \xi_n=f\tau_n ,
\]
where $0\le f\le F$ is continuous on $K$ with
$\int f\dd\zeta=1$. For each such $f$ all weak limits of
$\xi_n$ are dominated by $f\zeta$ and have mass at least
$1-\epsilon$, since the omitted mass of $\zeta$ in any
subsequential limit of $\tau_n$ is at most $\epsilon/F$.
The bounds in \eqref{e:selectball} hold for $\xi_n$ with
constants independent of $f$.

\smallskip
\noindent\emph{Removing violations.}
For $k>n/2$ the cost in $\xi_n$-mass is $o(1)$ by \eqref{e:far}
and the density bound. For $K'\le k<\delta_1 n$ the cost
is at most
\begin{equation}\label{e:early}
   C'\!\!\sum_{\substack{j\ {\rm dyadic}\\ K'/2\le j\le\delta_1 n}}
                      j(e^{-b'j}+1/n)
\end{equation}
by the same covers and the ball bound, for some $b'>0$.
Choose $K'$ sufficiently large, then $0<\delta_1<c$
sufficiently small, so that this is less than $\epsilon$.
All these choices precede that of $f$.

Throughout $[\delta_1 n,n/2]$ the old bounds hold on the selected
intervals for $s_0$ by \eqref{e:detlocal}. The same estimates
give the desired hit with $k_i\ge k_0$ for large $n$.
The other samples on the list satisfy their bounds there by
noncoincidence, using this hit and a common threshold strictly
below one and above all the $1-\delta$ and $q+\eta/2$.

For the finitely many old tests at $k<K'$ use the
relaxation to $\delta+\eta$. They hold on a relative neighbourhood
of $\supp\mu$ in $K$. Choose $f$ supported inside this and the
prescribed neighbourhood, approximating the density of $\mu$
arbitrarily closely in $L^1(\zeta)$ with the indicated bound.
This is possible by regularity, continuous approximation and
normalization.

Restrict each $\xi_n$ to the closed conditions with the relaxed
thresholds and normalize it to a probability $\mu_n$. For
sufficiently large indices the denominators are at least
$1-4\epsilon$. Consequently all weak limits are dominated by
\begin{equation}\label{e:limit}
                           (1-4\epsilon)^{-1} f\zeta .
\end{equation}
The same holds for weak limits of finite averages starting
arbitrarily late, by testing nonnegative continuous functions.
By \eqref{e:selectball}, the $\mu_n$ satisfy \eqref{e:kind1}
in (R) and \eqref{e:kind2} in (A), with constants independent
of $f$. Indeed in (R) use $C e^{Dcn-\beta t}\le C e^{-\beta t/2}$
for $t>an$ and take the smaller of $\gamma$ and $\beta/2$
as the power exponent. In (A) use the bounded density of $\zeta$
with respect to length.

\smallskip
\noindent\emph{Taking finite averages.}
Use the chosen weights over arbitrarily late indices, with
$W$ arbitrarily large. All limits in \eqref{e:limit} are
probabilities differing from $f\zeta$ by $O(\epsilon)$ in
total variation. This proves the required weak control for
$\epsilon$ small and $f$ sufficiently accurate. Every finite
average retains both support assertions.

For the energy test, Lemma~\ref{l:average} bounds the limiting
energy along any weakly convergent subsequence by
$(1-4\epsilon)^{-2}I_P(f\zeta)$. The energies of the continuous
approximations tend to $I_P(\mu)$ by truncation, with the
uniform bound $F$ on densities. Indeed $I_P(\zeta)<\infty$
by \eqref{e:small} and \eqref{e:delta} in (R), and
\eqref{e:B} and bounded Lebesgue density in (A). This proves
the energy assertion by choosing $\epsilon$ sufficiently small.

For the gauge test take $(1-4\epsilon)^{-1}<1+\eta$.
By \eqref{e:haverage} we can first choose $r_0$ small, independently
of $f$, then take $W$ large to handle all $r\le r_0$ by
$\eta h(r)$ alone. For $r\ge r_0$ use \eqref{e:limit},
taking the $L^1$ error in $f$ sufficiently small relative to
$\eta h(r_0)$. Along a weakly convergent subsequence convergence
is uniform on intervals, since the limiting measure is atomless.
This follows by subdivision at finitely many continuity points.
Thus \eqref{e:oneside} holds for a sufficiently late average.
\end{proof}

\section{The exact levels}\label{s:all}

\subsection{Keeping all the constraints}

Start from any probability with bounded density relative to
$\zeta$. At every step we retain such a probability, a finite
list of constraints and a compact neighbourhood of the
support. Visit each sample infinitely often. For each $s$
choose a countable dense list in $F_s\setminus\{1\}$ if
nonempty, scheduling each member infinitely often at visits to
$s$. At step $j$ with scheduled value $p$, choose a rational
$q\in(0,1)$ with $|q-p|<1/j$, so close that
$\dist(q,F_s)<\delta$ for every old constraint on $s$.
Apply Lemma~\ref{l:excursion} with $k_0=j$ and
$0<\eta_j\le1/j$, inside the interior of the previous
neighbourhood. The new condition
$|u_k^{(s)}-p|+r_k^{(s)}<2/j$ for some $k\ge j$ is open.
When $F_s=\{1\}$ omit this operation.

At every visit to $s$, impose also the new constraint with
$\delta=1/j$ from a sufficiently late time onwards. Restrict
the probability to this closed condition and normalize.
This loses arbitrarily little mass by \eqref{e:far} for the
new test and the bounded density relative to $\zeta$ at this
step. In particular one can make the normalizing factor at
most $1+\eta_j$. The restriction preserves every older
constraint in its current form. Choose a compact neighbourhood
with the new support in its interior, contained in the interior
of the old neighbourhood and in the new open condition if imposed.

Take the $\eta_j$, weak distances and, for the energy tests,
energy increases summable with totals as small as desired.
For the weak distance use the bounded Lipschitz metric on $K$.
The restriction step costs arbitrarily little also in energy
increase, by positivity. The limit is supported on the nested
compact intersection, so all hits hold. For each
constraint the closed condition with its tolerance increased
by the sum of all later relaxations has full limit mass, hence
contains the support. These sums tend to zero along the visits.
Equations \eqref{e:exclude} and \eqref{e:include} and closure
now give exactly $F_s(a)=F_s$ at every point of the limiting
support, for every sample.

\subsection{Energies}

The energy of the limit is at most the initial energy plus
the sum of the increases, by lower semicontinuity. Taking
total errors tending to zero gives weak approximation with
convergence of energies. In (R), apply Lemma~\ref{l:initial}
inside $U$, covering each compact support there by finitely
many closed intervals contained in regular intervals in
$U\cap\operatorname{int}J$. The events are independent of
$U,P,\mathcal F$. This proves \eqref{e:energy} and the approximation
assertion. The compact infinite-measure conclusion follows from
Section~\ref{s:average}, beginning with normalized length on
a compact interior interval. Thus the proofs of
Theorems~\ref{t:log}--\ref{t:energy} are complete.

In (A), starting from the normalized restriction to $K$
gives the positive capacity in Theorem~\ref{t:arbitrary}(ii).
If length on $I$ is absolutely continuous with respect to
$\rho$, take countably many increasing compact sets $K$
satisfying \eqref{e:fineK}, exhausting $I$ up to a length-null
set. Existence follows by differentiation and inner regularity,
taking finite unions. A bounded Lebesgue density of compact
support in $I$ can be restricted to these sets with arbitrarily
small loss, then its density relative to $\zeta$ truncated
and the law normalized. Both operations converge in energy
by dominated convergence. Use the smoothing approximation in
Section~\ref{s:average}. This proves the full assertion in (ii).

\subsection{Hausdorff measures}

For the gauge test in (A) denote the successive laws by
$\mu_j$ and their limit by $\nu$. Iterating \eqref{e:oneside}
with the normalizing factors at most $1+\eta_j$, and using
the open ball inequality for weak limits, gives
\[
   \nu(B(x,r))\le C\left(\mu_j(B(x,r))+
                              h(r)\sum_{i>j}\eta_i\right)
\]
with $C=\prod_i(1+\eta_i)^2<\infty$. Each fixed $\mu_j$
has bounded Lebesgue density. Divide by $h(r)$, let $r\downarrow0$
and then $j\to\infty$. This yields $\nu(B(x,r))=o(h(r))$
uniformly in $x$. Since $h(2r)\le2h(r)$ near zero, covering by
balls gives infinite $\cH^h$-measure of the compact support,
as claimed in Theorem~\ref{t:gauge}(ii).

\section{Irregular tests and a singular rotation measure}\label{s:fine}
\subsection{The effective cost of an interval}

For a profile satisfying \eqref{e:B} the capacity of an interval
of length $r=e^{-t}\le1$ is comparable with $1/B(t)$.
Indeed normalized length has energy at most $2B(t)$. For any
probability there, subdivision into $\lceil e^{u-t}\rceil$
cells bounds the pair mass at distance at most $e^{-u}$
from below by $\tfrac12 e^{t-u}$ for $u\ge t$. Hence the energy
is at least
\[
 P(t)+\tfrac12\int_t^\infty e^{t-u}\dd P(u)
                             \ge\tfrac12 B(t) .
\]
The same upper bound on capacity holds for every set of this
diameter. Thus the convergent assertion of
Theorem~\ref{t:arbitrary} follows from the covers in
Section~\ref{s:count} and \eqref{e:condense}.

\subsection{The obstruction}\label{s:singular}

We prove parts (iii) of Theorems~\ref{t:gauge} and
\ref{t:arbitrary}. Suppose $\rho|_I$ is singular. Choose compact
null sets $F_j\subset I$ such that
$\rho(I\setminus F_j)\le 2^{-j}$, $j\ge1$. Start with $A_1=1$.
Once $A_j$ has been chosen, choose $t_j$ sufficiently large, put
\[
         r_j=e^{-t_j},\qquad b_j=A_j r_j,\qquad
         A_{j+1}=\exp(2/b_j),
\]
and continue. We can arrange
\begin{align*}
 A_j\Leb(F_j^{(10r_j)})&\le 2^{-j},&
               (1+t_j)b_j&\le 2^{-j},&
 A_{j+1}&\ge 2A_j,\qquad
              t_{j+1}>t_j+4/b_j ,
\end{align*}
where the superscript denotes an open neighbourhood. Set
\begin{equation}\label{e:badgauge}
 h(e^{-t})=\min\{b_j,A_{j+1}e^{-t}\}
                     \quad (t_j\le t\le t_{j+1}).
\end{equation}
Extend by the constant $b_1$ for $r\ge r_1$ and set $h(0)=0$.
The pieces match, $h$ is nondecreasing, and $h(r)/r$ is
nonincreasing. The constant part of each piece lasts until
$s_j=2/b_j+\log(1/b_j)$, so
$\sum_n h(e^{-n})=\infty$. For each fixed $c>0$, however,
\begin{equation}\label{e:group}
       \sum_{\substack{n\ {\rm dyadic}\\ t_j\le cn<t_{j+1}}}
                n h(e^{-cn})\le C_c .
\end{equation}
Up to $s_j$ this follows by summing a geometric progression.
Afterwards even the sum over all integers is bounded by
$C_c(1+s_j)b_j$.

For a fixed $b<1$ use the marked grids of Section~\ref{s:count}
with $\alpha=1$, $\alpha'=2$ and mesh between $e^{-cn}$ and
$2e^{-cn}$ for the corresponding fixed $c>0$. Work on a compact
subinterval of $I$ in the interior of $J$, so all triples in
question lie in $I$ for large $n$. Group the dyadic indices
by \eqref{e:group}. For all grids of group $j$ together, the
cells whose triples touch $F_j$ are covered by the cells of
\emph{one} grid of mesh $r_j$ meeting $F_j^{(8r_j)}$. Their
total cost is at most
\[
        \frac{b_j}{r_j}\Leb(F_j^{(10r_j)})\le 2^{-j}.
\]
For the other marked cells and all sufficiently large indices,
the cost at $n$ is bounded by
\[
       C h(e^{-cn})\sum_{\substack{Q\ {\rm grid\ cell}\\
                               3Q\subset I\setminus F_j}} Z_{2n}(3Q).
\]
Indeed apply Lemma~\ref{l:force}, with $h(2r)\le2h(r)$.
The expectation of this measurable majorant is at most
$C n h(e^{-cn})2^{-j}$ by \eqref{e:meanZ} and bounded overlap.
The sum over all groups is therefore finite almost surely.
Exhaust the interval and let $b$ increase to one along a sequence.
This gives $\cH^h(S_e\cap I)=0$ almost surely.

For the energy assertion take a continuous profile equal to
$1/b_j$ on $[t_j+1,t_{j+1}]$, interpolating linearly from the
preceding value on the first unit of each piece, starting from
one. The integral in \eqref{e:B} is finite since
$\sum 1/A_j<\infty$. Throughout the $j$th piece,
\begin{equation}\label{e:bequiv}
      B(t)\asymp 1/b_j+e^t/A_{j+1}
                          \asymp 1/h(e^{-t}).
\end{equation}
For the first lower term integrate at and just after $t+1$,
and for the second use $[t_{j+1}+1,t_{j+1}+2]$.
For the upper bound sum the integrals over all later pieces,
using geometric growth of $A_j$. Thus the effective series
diverges, but $\cp_P(S_e\cap I)=0$ almost surely by the
interval bound of Section~\ref{s:fine} and subadditivity.

\section{An entropy test for singularity}\label{s:entropy}

Here is one way to obtain the singular case of
Section~\ref{s:fine}. Let $U$ be an open subinterval of
the interior of $J$. Suppose the projective product, as a
function on $U$, has a countable law of finite Shannon entropy
$H_k$ for some length $k$. Equal projective actions on the
whole interval are counted together. Put
\[
    h_U=\inf_k H_k/k ,
\]
over such lengths, using natural logarithms. In particular
for a finite alphabet this is at most the letter entropy.

\begin{proposition}\label{p:ent}
For $\rho$-almost every $p\in U$,
\begin{equation}\label{e:lowdim}
          \liminf_{r\downarrow0}
             \frac{\log \rho(B(p,r))}{\log r}
                            \le \frac{h_U}{\lambda(p)} .
\end{equation}
On any open patch where $\lambda>L>0$, the restriction of $\rho$
in $U$ is carried by a set of Hausdorff dimension at most $h_U/L$.
In particular it is singular where $\lambda>h_U$.
\end{proposition}

\begin{proof}
Fix one $k$ and put $H=H_k/k$. As $n$ tends to infinity through
multiples of $k$, almost surely the probability of the observed
projective product on $U$ is at least $e^{-(H+\epsilon)n}$
eventually. Indeed the product probability is at least that
of the ordered list of $k$-blocks of projective actions, and
the log probability of this list satisfies the strong law.

Use a compact interval $V\subset U$ on which $\lambda>L>0$.
Take the centres in $V$ with
$m_i/n\in[1/2-2\epsilon,1/2-\epsilon]$, $0<\epsilon<1/8$.
Choose $0<\gamma<(1-4\epsilon)L$ and set $d_n=e^{-\gamma n}$.
By Section~\ref{s:shape} every corresponding $I_i$ eventually
has diameter less than $d_n$ and contains crossings for a fixed
positive fraction of phase pairs. Once the product is observed,
the very same crossings occur for every realization with that
projective product on $U$. The count in \eqref{e:cross} is
unchanged by a common integer translation of the lifts.
Applying \eqref{e:meanZ} on the resulting fixed interval gives
\[
                 \rho(I_i)\ge c_1 e^{-(H+\epsilon)n}/n.
\]
Here the expectation is over a fresh word. No conditioning on
the choice of $I_i$ in that word is involved.

Consider the deterministic open sets
\[
        G_n=\{x\in U: \rho(B(x,d_n))>e^{-(H+2\epsilon)n}\}.
\]
They contain all those $I_i$ eventually. For any open interval
$W$ compactly contained in the interior of $V$,
\eqref{e:distrib} gives at least
$(\epsilon\rho(W)-o(1))n$ of them contained in $W$, by first
restricting to smaller intervals. Hence \eqref{e:dom} applied
to $G_n\cap W$, followed by Fatou's lemma for its measurable
right hand side, gives
\[
          \liminf_n \rho(G_n\cap W)\ge c\epsilon\rho(W).
\]
The constant is independent of $W$. The limsup of the $G_n$
has at least this same fraction in each $W$, so has full
$\rho$-measure there by the differentiation theorem. This gives
the bound $(H+2\epsilon)/\gamma$ on the lower local dimension.
Let $\gamma$ increase, $\epsilon$ decrease and use countably
many patches and block lengths to get \eqref{e:lowdim}.
The dimension assertion follows by covering with arbitrarily
small balls of mass at least $r^s$ for each $s>h_U/L$ and
taking a disjoint subfamily whose fivefold dilates cover.
\end{proof}

\section{Single-site potentials}\label{s:examples}

Let $M_v(E)$ denote \eqref{e:and} with potential $v$. For the
one-dimensional Anderson model the almost sure spectrum is
$[-2,2]+\supp V_1$, as recalled in \cite[Remark 1.7]{GK}.
Take a compact interval in this set. Reverse the parameter
and group the factors in independent pairs $M_wM_v$.

For $z=(x,y)$ and $u=(E-v)x-y$,
\[
        \det(M_wM_v z,\partial_E(M_wM_v)z)=-x^2-u^2.
\]
Thus \eqref{e:speed} holds for the pairs after reversal, by
uniform bounds on the letters and their inverses. Comparing
two pairs with one site fixed gives nontrivial unipotents in
the generated group, one fixing the horizontal and one the
vertical line. Indeed take $M_wM_{w'}^{-1}$ and
$M_{v'}^{-1}M_v$. Their only finite invariant sets separately
are contained in their respective fixed lines. Finally there
is a support value $v$ with $|E-v|\le2$, and repetition of
$M_v$ has at most linear growth. This verifies the assumptions.
The exponent per pair is twice that per site, and the unpaired
last step costs $O(1)$ in log norm. All conclusions therefore
apply to the original sequence, including the joint limit
sets and the assertion on comparable times.

The measure $\rho$ in the reversed coordinate is twice the
density of states measure, reflected accordingly. To see
the factor, the Dirichlet eigenvalues on $2n$ sites occur
exactly when the horizontal line maps to the vertical one.
Counting these crossings in an interval, taking expectation
and dividing by $2n$ gives $\rho/2$ in the limit by
\eqref{e:mean}. The expected normalized eigenvalue measures
converge to the density of states measure: for polynomial tests
this follows by averaging diagonal entries, with a bounded
number of boundary sites for each power, and the spectra are
uniformly bounded. One can first test intervals with continuity
endpoints and then use atomlessness of $\rho$ in the interior.

\subsection{A bounded density}

If the single-site law has density bounded by $M$, the density
of states measure has the same bound. Indeed in a finite
Dirichlet box the diagonal resolvent entry at site $j$ for
$E+i\eta$, $\eta>0$, conditional on all other sites, has the
form $(V_j-z)^{-1}$ with $\operatorname{Im}z>0$ by the Schur
complement. Integrating its imaginary part in $V_j$ gives at
most $\pi M$. Take normalized traces and test with nonnegative
continuous functions of compact support in $E$. Let $\eta$
decrease to zero using the Poisson kernel, then pass to the
limit in box size. The rotation measure has full support on
our interval, so the absolutely continuous case of both tests
applies on every open subinterval.

\subsection{Strong disorder}

The singularity of the density of states at large disorder
has a long history. For the binary law see Carmona, Klein and
Martinelli \cite{CKM} and Martinelli and Micheli \cite{MM}.
For the entropy to Lyapunov ratio in bounds on H\"older
regularity of Lyapunov exponents in certain families of random
cocycles, see \cite[Theorem 1.2]{BCDFK}.
Proposition~\ref{p:ent} concerns a pointwise dimension of the
rotation measure. We include a direct example allowing us to
apply both obstruction statements.

Take $K\ge3$ equally likely values $0,M,\ldots,(K-1)M$.
For all sufficiently large $M$ the per-site Lyapunov exponent
on the spectrum is at least
\begin{equation}\label{e:example}
          \big((1-1/K)^2-1/K\big)\log M-C_K .
\end{equation}
Indeed start a step from a real unit vector $(x,y)$.
Exclude one value of the potential minimizing
$|(E-v)x-y|$, breaking ties deterministically.
For every remaining value this expression is at least
$M|x|/2$ by spacing, and is also at least a fixed positive
$c_K$. For the latter, if $M|x|$ is sufficiently small use
$|E-v|\le 2KM$ and $|y|$ close to one, and otherwise use
the first bound. After such a good step the normalized first
component has absolute value at least $1/2$, since the new
second component is $x$. Two successive good steps give
expansion at least $M/4$ on the second one. A bad step costs
at most $\log(C_K M)$ in log norm. The conditional probability
of a good step given all preceding ones is $1-1/K$.
Summing the expected log expansions along any fixed unit
initial vector gives \eqref{e:example}.

The coefficient of $\log M$ is positive. Consequently for
large $M$ the exponent per pair exceeds the entropy $2\log K$
of the pair. The rotation measure is singular throughout the
interior by Proposition~\ref{p:ent}. Thus for these products
the exceptional set has full logarithmic capacity in every
spectral interval, yet the divergent tests for general gauges
and kernels can both fail.

\subsection{Time between excursions}

We close with a distinction about the time scales in
Proposition~\ref{p:gaps}. For $0<b<1$ its linear cutoff
$(1+b)/(1-b)$ in a single sample is optimal. Indeed at
every point of $S_0$, take a subsequence with limit
$C_{0,1}$. The times in \eqref{e:below} run from $1/(1+b)$
to $1/(1-b)$, and any pair of interior times gives strict
inequalities, which persist after rounding. For each $B>(1+b)/(1-b)$
and $0<\gamma<\beta(1-b)\lambda_*$, almost surely for all sufficiently
large $k$ with $u_k\le b$, any later time $l\ge Bk$ at the same
parameter with $u_l\le b$ must satisfy $l>e^{\gamma k}$.
For independent samples
with bounded single-site density one can use $\beta=1$ in
that proposition. What is the optimal exponential rate
locally, when both samples are required to have a prescribed
lower fraction at the same parameter?

\clearpage
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup
\small
\par\medskip\noindent{\small\href{https://github.com/AxelHu/lean-formalizations/tree/89d51eec80a48e67158bf21c7e25faf5507f4c1b/exceptional-products}{Lean proofs and reproduction guide}\quad\textperiodcentered\quad\href{https://github.com/AxelHu/lean-formalizations/blob/89d51eec80a48e67158bf21c7e25faf5507f4c1b/exceptional-products/Routes.lean}{Formal statements}}\par

\endgroup
\end{document}